\documentclass[11pt,reqno]{amsart}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{url}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={The fastest mixing Markov chain on complete binary trees}, pdfauthor={Dylan Ireland}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{conjecture}[theorem]{Conjecture}
\numberwithin{equation}{section}

\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\norm}[1]{\|#1\|}
\newcommand{\ps}{p^*}
\newcommand{\Ps}{P^*}
\newcommand{\ls}{\lambda^*}
\newcommand{\file}[1]{\texttt{#1}}

\title{The fastest mixing Markov chain on complete binary trees}
\author{Dylan Ireland}
\date{December 2026}

\begin{document}

\begin{abstract}
Boyd, Diaconis, Parrilo and Xiao asked in 2007 for the symmetric Markov chain on the complete binary tree with
$n$ levels of edges whose second largest eigenvalue modulus is as small as possible. They conjectured that it has
the transition probability $\frac13(1-(-\frac12)^k)$ on all edges between the levels $k-1$ and $k$, for every $n$.
We prove this and show that no other symmetric chain on the tree reaches the minimum. The proof uses one test
function $f$, an eigenfunction of the conjectured chain: for every edge $xy$ the number $(f(x)-f(y))^2$ is a sum
$w(x)+w(y)$ with weights that are zero at the leaves and positive elsewhere, and the conjectured chain stays at no
vertex except the leaves. The proof also works for complete $r$-ary trees. For a family of problems that contains
the case $r\ge3$ and has the binary tree as a limit case, Jafarizadeh stated the optimality without a proof. The chain itself is already in the
thesis of B\'en\'ezit from 2009, where it minimizes an upper bound for the relaxation time.
\end{abstract}

\maketitle

\section{Introduction}

\subsection{The problem}

Let $G$ be a finite connected graph with $N$ vertices. A \emph{symmetric chain} on $G$ is a symmetric matrix
$P=(P(x,y))$, indexed by the vertices, with nonnegative entries and row sums $1$, such that $P(x,y)=0$ for all
$x\ne y$ that are not joined by an edge. It is the transition matrix of a Markov chain that in every step crosses
an edge or stays where it is. Let $1=\lambda_1(P)\ge\lambda_2(P)\ge\dots\ge\lambda_N(P)\ge-1$ be its eigenvalues. The
smaller the number $\mu(P)=\max\{\lambda_2(P),-\lambda_N(P)\}$ is, the faster the chain converges to the uniform
distribution in the long run. Boyd, Diaconis and Xiao \cite{BDX} asked for the symmetric chains on $G$ with the
smallest value of $\mu$. They are called \emph{fastest mixing}. They exist because $\mu$ is a convex function on a
compact convex set.

For $r\ge2$ and $n\ge1$ let $T_{r,n}$ be the complete $r$-ary tree with $n$ levels of edges. The root has level $0$,
every vertex of a level $k<n$ has $r$ children of level $k+1$, and the vertices of level $n$ are the leaves. The other
vertices, also the root, are called \emph{inner vertices}. The binary tree $T_{2,n}$ is one of the examples of Boyd,
Diaconis, Parrilo and Xiao \cite{BDPX}. Since $\mu$ is convex, one can average over the automorphisms of the tree, and
only $n$ unknown probabilities remain, one for each level of edges.

\begin{conjecture}[Boyd, Diaconis, Parrilo and Xiao {\cite[Section 5.3, Complete binary trees]{BDPX}}]\label{conj}
For every $n\ge1$ the minimum of $\mu$ on $T_{2,n}$ is attained by the symmetric chain that has the probability
$\frac13(1-(-\frac12)^k)$ on all edges between the levels $k-1$ and $k$, for $1\le k\le n$.
\end{conjecture}

These numbers begin with $\frac12,\frac14,\frac38,\frac5{16}$ and do not depend on $n$. The conjecture is in the arXiv
version of \cite{BDPX}, without a number. The version that was published in 2009 does not contain this example.

\subsection{The result}

Let $\Ps$ be the symmetric chain on $T_{r,n}$ that has the probability
\begin{equation}\label{eq:p}
  \ps_k=\frac1{r+1}\Bigl(1-\Bigl(-\frac1r\Bigr)^k\Bigr)
\end{equation}
on all edges between the levels $k-1$ and $k$, for $1\le k\le n$. Lemma~\ref{lem:p} shows that there is such a chain.

\begin{theorem}\label{thm:main}
Let $r\ge2$ and $n\ge1$. Every symmetric chain $P$ on $T_{r,n}$ satisfies $\mu(P)\ge\mu(\Ps)$, with equality only for
$P=\Ps$. Moreover $\mu(\Ps)=\lambda_2(\Ps)$, and this number is the largest eigenvalue of the symmetric tridiagonal
$n\times n$ matrix $B$ that has the diagonal $(0,\dots,0,1-\ps_n)$ and the entries $\sqrt r\,\ps_2,\dots,\sqrt r\,\ps_n$
next to the diagonal.
\end{theorem}

For $r=2$ this proves Conjecture~\ref{conj}, and $\Ps$ is the only fastest mixing chain, also among the chains with
different probabilities on the edges of a level. For example, the minimum on $T_{2,2}$ is $\frac18(3+\sqrt{17})$. The
proof shows that $\Ps$ is also the only symmetric chain on $T_{r,n}$ with the smallest second eigenvalue
$\lambda_2(P)$.

The lower bound for $\lambda_2(P)$ uses one test function $f$ for all $P$, and weights $w(x)$ with
$|f(x)-f(y)|^2=w(x)+w(y)$ for every edge $xy$. Roch \cite[Proposition 1]{Roch} proved bounds of this kind for every
graph and showed by duality that the best of them is exact if $f$ may have values in $\mathbb R^N$, see also
\cite[Section 2]{OTZ}.

\subsection{What was known}

For $n=1$ the tree is a star, and $\Ps$ is optimal by the result on edge-transitive graphs in
\cite[Section 3.1]{BDPX}. For $n\ge2$ we found no proof in the literature.

The chain $\Ps$ appears for all $r\ge2$ in the thesis of B\'en\'ezit \cite{Ben} of 2009. Section~4.3 there treats trees in which all leaves
have the same level and all vertices of a level $i<n$ have the same number $m_i\ge2$ of children, and symmetric chains with one probability
for each level. Theorem~4.3.3 gives an upper bound for $1/(1-\lambda_2(P))$, and Theorem~4.3.4 shows that the chain that never stays at an
inner vertex minimizes this bound. For complete $r$-ary trees the thesis has the formula \eqref{eq:p}. It says that the bound is minimized
and not the relaxation time itself, and it does not mention Conjecture~\ref{conj}. Section~4.3.5 conjectures from simulations that
$-\lambda_N(P)<\lambda_2(P)$ for these chains. For $\Ps$ the inequality with $\le$ is part of Lemma~\ref{lem:last}. For all symmetric chains
on a tree with positive probabilities at most $\frac12$ on the edges it was announced by He \cite{He} on 15 December 2026. That note has been
removed from Zenodo, and we have seen only its abstract.

The optimality of $\Ps$ was stated before in a
closely related case. Jafarizadeh \cite{J20} studies reversible chains on trees in which every vertex of a level $i<n$
has $m_i$ children, with a prescribed stationary distribution that is proportional to $\pi_i$ at level $i$. The section
\emph{Special Case of Symmetric Tree Topology} of \cite{J20} says that if
\begin{equation}\label{eq:J}
  m_0\pi_1>2\pi_0\qquad\text{and}\qquad 2m_i\pi_{i-1}\pi_{i+1}>m_{i-1}\pi_i^2\quad(1\le i\le n-1),
\end{equation}
then it can be shown that a certain chain is optimal. Apart from a misprint in the formula this is the chain that never
stays at an inner vertex. We found no proof of the statement there, and Conjecture~\ref{conj} is not mentioned. The
uniform distribution on $T_{r,n}$, that is $m_i=r$ and $\pi_i=1$, satisfies \eqref{eq:J} if $r\ge3$. For $r=2$ the first
condition fails, because its two sides are equal. But with $\pi_0=1-\varepsilon$, $0<\varepsilon<\frac12$, and $\pi_i=1$
for $i\ge1$ both conditions hold, and for $\varepsilon\to0$ the statement would give Conjecture~\ref{conj}, without the
uniqueness. So the claim that $\Ps$ is optimal goes back to \cite{J20} for $r\ge3$, and in effect also for $r=2$. We add
a proof, which does not use \cite{J20}, and the uniqueness. The explicit formulas in \cite{J20} for trees with two
levels of edges do not settle $T_{2,2}$. It belongs to Case~3 there, whose formulas give the probability $1$ to both edges
at the root, and this is not a Markov chain.

The optimal weights on $T_{r,n}$ that Jafarizadeh found in \cite{J10} solve another problem, in which the entries $P(x,x)$
may be negative. For $n\ge2$ they are negative at level $1$ there.

\section{The chain \texorpdfstring{$\Ps$}{P*} and its eigenfunction}\label{sec:f}

We fix $r\ge2$ and $n\ge1$. Let $V$ be the set of the $N=1+r+\dots+r^n$ vertices of $T_{r,n}$, and let $o$ be the root. We
write $|x|$ for the level of a vertex $x$ and $x^-$ for the parent of $x\ne o$. A symmetric chain $P$ is determined by the
numbers $p_x=P(x,x^-)$ with $x\ne o$, because its row sums are $1$. For complex functions $g,h$ on $V$ let
$\ip gh=\sum_xg(x)\overline{h(x)}$ and $\norm g^2=\ip gg$. Since $((I-P)g)(x)=\sum_{y\ne x}P(x,y)(g(x)-g(y))$ and $P$ is
symmetric, we have
\begin{equation}\label{eq:form}
  \ip{(I-P)g}g=\sum_{x\ne o}p_x\,|g(x)-g(x^-)|^2.
\end{equation}

\begin{lemma}\label{lem:p}
We have $r\ps_1=1$ and $\ps_k+r\ps_{k+1}=1$ for $k\ge1$. Moreover $0<\ps_k\le\frac12$ for $k\ge1$, and
$\ps_k\le\frac38$ for $k\ge2$.
\end{lemma}

\begin{proof}
The equations follow from \eqref{eq:p} and $r(-\frac1r)^{k+1}=-(-\frac1r)^k$. Since $(-\frac1r)^k$ lies between
$-\frac1r$ and $\frac1{r^2}$, we have $0<\ps_k\le\frac1r$. For $r\ge3$ this gives the bounds. For $r=2$ and $k\ge2$ we
use $(-\frac12)^k\ge-\frac18$.
\end{proof}

So $\Ps$ is a symmetric chain. It has $\Ps(x,x)=0$ at every inner vertex $x$, and $\Ps(x,x)=1-\ps_n$ at every leaf $x$.

We number the subtrees below the root from $1$ to $r$ and put $\zeta=e^{2\pi i/r}$, so $\zeta=-1$ for $r=2$. Let $W$ be the
space of the functions $g$ on $V$ for which there are complex numbers $g_1,\dots,g_n$ such that $g(o)=0$ and
$g(x)=\zeta^jg_{|x|}$ for all $x$ in the subtree with the number $j$. We put $g_0=0$. Since $\zeta+\zeta^2+\dots+\zeta^r=0$,
the functions in $W$ have the sum $0$, and $\Ps$ maps $W$ into itself. For $g\in W$ we have
\begin{equation}\label{eq:W}
  (\Ps g)_k=\ps_kg_{k-1}+r\ps_{k+1}g_{k+1}\quad(1\le k<n),\qquad (\Ps g)_n=\ps_ng_{n-1}+(1-\ps_n)g_n.
\end{equation}
Since $\norm g^2=\sum_{k=1}^nr^k|g_k|^2$, the numbers $r^{k/2}g_k$ are the coordinates of $g$ in an orthonormal basis of
$W$, and in this basis $\Ps$ acts on $W$ as the matrix $B$ of Theorem~\ref{thm:main}. Let $\ls$ be the largest eigenvalue
of $B$. The entries of $B$ are nonnegative, and $B$ is irreducible because all $\ps_k$ are positive. By the theorem of
Perron and Frobenius $B$ has an eigenvector for $\ls$ with positive entries. Let $f\in W$ be the function that belongs to
it. Then $\Ps f=\ls f$, $f_0=0$, and $f_k>0$ for $1\le k\le n$. Since $f$ is not constant and all $\ps_k$ are positive,
\eqref{eq:form} gives $(1-\ls)\norm f^2=\ip{(I-\Ps)f}f>0$, and so $\ls<1$. We put $d_k=f_k-f_{k-1}$ for $1\le k\le n$. By
\eqref{eq:W} and Lemma~\ref{lem:p} the equation $(I-\Ps)f=(1-\ls)f$ says that
\begin{equation}\label{eq:ev}
  (1-\ls)f_k=\ps_kd_k-r\ps_{k+1}d_{k+1}\quad(1\le k<n),\qquad (1-\ls)f_n=\ps_nd_n.
\end{equation}

\begin{lemma}\label{lem:w}
We have $d_1>d_2>\dots>d_n>0$. There are numbers $w_0,\dots,w_{n-1}>0$ and $w_n=0$ such that $w_{k-1}+w_k=d_k^2$ for
$1\le k\le n$.
\end{lemma}

\begin{proof}
The last equation in \eqref{eq:ev} gives $d_n>0$. If $1\le k<n$ and $d_{k+1}>0$, then \eqref{eq:ev} and Lemma~\ref{lem:p}
give $\ps_kd_k>r\ps_{k+1}d_{k+1}=(1-\ps_k)d_{k+1}\ge\ps_kd_{k+1}$, and hence $d_k>d_{k+1}$. This proves the
first statement. We put $w_n=0$ and $w_{k-1}=d_k^2-w_k$ for $k=n,n-1,\dots,1$. Then $0\le w_k<d_k^2$ holds for
$k=n$. If it holds for some $k\ge2$, then $0<w_{k-1}\le d_k^2<d_{k-1}^2$. So it holds for $1\le k\le n$, and all numbers
$w_{k-1}=d_k^2-w_k$ are positive.
\end{proof}

\section{The lower bound and the uniqueness}\label{sec:lower}

\begin{proposition}\label{prop:lower}
Every symmetric chain $P$ on $T_{r,n}$ satisfies $\lambda_2(P)\ge\ls$. If $\lambda_2(P)=\ls$, then $P=\Ps$.
\end{proposition}

\begin{proof}
We put $w(x)=w_{|x|}$. For $x\ne o$ we have $|f(x)-f(x^-)|=d_{|x|}$, and so $|f(x)-f(x^-)|^2=w(x)+w(x^-)$. In the sum
\eqref{eq:form} for $g=f$ every edge at a vertex $x$ contributes its probability times $w(x)$, and the probabilities of
the edges at $x$ have the sum $1-P(x,x)$. Hence
\begin{equation}\label{eq:key}
  \ip{(I-P)f}f=\sum_{x\ne o}p_x\bigl(w(x)+w(x^-)\bigr)=\sum_{x\in V}w(x)\bigl(1-P(x,x)\bigr)\le\sum_{x\in V}w(x).
\end{equation}
For $P=\Ps$ there is equality, because $w(x)=0$ at the leaves and $\Ps(x,x)=0$ at the inner vertices. So the right-hand
side is $\ip{(I-\Ps)f}f=(1-\ls)\norm f^2$, and we get $\ip{Pf}f\ge\ls\norm f^2$ for every symmetric chain $P$. The sum of $f$
over $V$ is $0$. Since $P$ is real and symmetric and maps the constant function $1$ to itself, $\lambda_2(P)$ is the maximum
of $\ip{Pg}g/\norm g^2$ over all functions $g\ne0$ with the sum $0$. So $\lambda_2(P)\ge\ls$.

Now let $\lambda_2(P)=\ls$. Then $f$ attains this maximum, so it is an eigenfunction of $P$, that is,
$(I-P)f=(1-\ls)f$. We take this equation at a vertex $x$ of level $k\ge1$ in the subtree with the number $j$ and
divide it by $\zeta^j$. Together with \eqref{eq:ev} we get
\[
  p_xd_n=\ps_nd_n\ \text{ if }k=n,\qquad
  p_xd_k-\sum_yp_yd_{k+1}=\ps_kd_k-r\ps_{k+1}d_{k+1}\ \text{ if }k<n,
\]
where $y$ runs through the $r$ children of $x$. Since $d_n>0$, we have $p_x=\ps_n$ for all leaves $x$. If $1\le k<n$ and
$p_y=\ps_{k+1}$ for all vertices $y$ of level $k+1$, then $p_xd_k=\ps_kd_k$, and hence $p_x=\ps_k$, for all vertices $x$ of
level $k$. By induction from the leaves to the root $P=\Ps$.
\end{proof}

\section{The eigenvalues of \texorpdfstring{$\Ps$}{P*}}\label{sec:upper}

It remains to show that $\mu(\Ps)=\ls$. For $r=2$ the first lemma is contained in \cite[Section 5.3]{BDPX}.

\begin{lemma}\label{lem:second}
We have $\lambda_2(\Ps)=\ls$.
\end{lemma}

\begin{proof}
By Proposition~\ref{prop:lower} it is enough to show that $\lambda\le\ls$ whenever $\Ps g=\lambda g$ for a real function
$g\ne0$ with the sum $0$. Let $B'$ be the symmetric tridiagonal matrix with the diagonal $(0,\dots,0,1-\ps_n)$ and the
entries $\sqrt r\,\ps_1,\dots,\sqrt r\,\ps_n$ next to it. We number its rows and columns from $0$ to $n$. Without the row and
the column $0$ it is $B$.

First let $g$ be constant on every level, with the value $g_k$ at level $k$. Then $(r^{k/2}g_k)_{0\le k\le n}$ is an
eigenvector of $B'$ for $\lambda$. The largest eigenvalue of $B'$ is $1$, it is simple, and it belongs to the constant
functions. So $\lambda$ is another eigenvalue of $B'$, and $\lambda\le\ls$ by Cauchy's interlacing theorem.

Now suppose that $g$ is not constant on some level. The automorphisms of the tree that exchange the subtrees at two children
of one vertex $v$ and fix all other vertices generate, for all $v$ together, a group that is transitive on every level. So
$g\circ\sigma\ne g$ for such an automorphism $\sigma$. We choose $\sigma$ such that $v$ has the largest possible level $j$.
Then $g$ is constant on every level of the subtree at each child of $v$. So the function $g-g\circ\sigma$, which is an
eigenfunction for $\lambda$, vanishes outside the two subtrees that $\sigma$ exchanges and has opposite values $\pm a_k$ on
their vertices of level $k$. Hence $(r^{k/2}a_k)_{j<k\le n}$ is an eigenvector for $\lambda$ of the submatrix of $B'$ in the
rows and columns $j+1,\dots,n$. This is $B$ or a principal submatrix of $B$, and $\lambda\le\ls$ follows by interlacing.
\end{proof}

\begin{lemma}\label{lem:last}
We have $1-\ls\le\frac1{N-1}$ and $-\lambda_N(\Ps)\le\ls$.
\end{lemma}

\begin{proof}
Let $c=\frac1{N-1}$, and let $g\in W$ be the function with $g_1=\dots=g_n=1$. Then $\norm g^2=N-1$, and only the $r$ edges at
the root contribute to \eqref{eq:form}, so $\ip{(I-\Ps)g}g=r\ps_1=1$. Since $\ls$ is the largest eigenvalue of $\Ps$ on $W$,
we get $\ls\ge1-c$.

For $n=1$ the eigenvalues of $\Ps$ are $1$, $1-\frac1r=\ls$ and $-\frac1r$, and $\frac1r\le1-\frac1r$. Let $n\ge2$. We show
that $\nu=-\lambda_N(\Ps)$ is at most $1-c$. Let $Q$ be the matrix with $Q(x,y)=\Ps(x,y)$ for $x\ne y$ and
$Q(x,x)=-\Ps(x,x)$. Every edge joins two neighboring levels. So if $g$ is an eigenfunction of $\Ps$ for an eigenvalue
$\lambda$, then $x\mapsto(-1)^{|x|}g(x)$ is one of $Q$ for $-\lambda$. Hence $\nu$ is the largest eigenvalue of $Q$. The matrix
$I+Q$ is symmetric with nonnegative entries. By the theorem of Perron and Frobenius it has an eigenvector $u\ne0$ with
nonnegative entries for its largest eigenvalue $1+\nu$. Suppose that there is a positive function $h$ on $V$ with
\begin{equation}\label{eq:Qh}
  Qh\le(1-c)h.
\end{equation}
Then $(1+\nu)\ip uh=\ip u{(I+Q)h}\le(2-c)\ip uh$ and $\ip uh>0$, and so $\nu\le1-c$.

We choose $h(x)=h_{|x|}$ with $h_0=1$, $h_1=1-c$, and $h_k=1-4(k-1)c$ for $2\le k\le n$. The differences $D_k=h_{k-1}-h_k$
are $D_1=c$, $D_2=3c$, and $D_k=4c$ for $k\ge3$. From $N-1=r+\dots+r^n\ge2(2^n-1)$ and $2^n-1\ge3(n-1)$ we get
\begin{equation}\label{eq:c}
  c\le\tfrac16\qquad\text{and}\qquad 1\ge h_k\ge1-\frac{2(n-1)}{2^n-1}\ge\frac13\quad(0\le k\le n).
\end{equation}
At the root $(Qh)(o)=r\ps_1h_1=h_1=(1-c)h_0$. At a vertex $x$ of level $k$ with $1\le k<n$ we have $r\ps_{k+1}=1-\ps_k$ and
\[
  (Qh)(x)=\ps_kh_{k-1}+(1-\ps_k)h_{k+1}=h_k-\bigl((1-\ps_k)D_{k+1}-\ps_kD_k\bigr).
\]
By Lemma~\ref{lem:p} the difference in the brackets is $(3-4\ps_1)c\ge c$ for $k=1$, and at least $(4-8\ps_k)c\ge c$ for
$k\ge2$. So $(Qh)(x)\le h_k-c\le(1-c)h_k$. At a leaf $x$ we have
\[
  (Qh)(x)=\ps_nh_{n-1}-(1-\ps_n)h_n=\ps_nD_n-(1-2\ps_n)h_n.
\]
This is at most $(1-c)h_n$, because $\ps_nD_n\le\frac38\cdot4c\le\frac14$ and
$(2-2\ps_n-c)h_n\ge(2-\frac34-\frac16)\cdot\frac13=\frac{13}{36}$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
By Lemmas~\ref{lem:second} and~\ref{lem:last} we have $\mu(\Ps)=\lambda_2(\Ps)=\ls$. By Proposition~\ref{prop:lower} every
symmetric chain $P$ satisfies $\mu(P)\ge\lambda_2(P)\ge\ls$. If $\mu(P)=\ls$, then $\lambda_2(P)=\ls$, and hence $P=\Ps$.
\end{proof}

\section{Programs}\label{sec:programs}

The proof does not use the two ancillary Python programs, which need no packages. For $28$ trees $T_{r,n}$ with $2\le r\le6$
and up to $2047$ vertices, \file{verify.py} finds a fraction $a$ and proves without rounding that $\lambda_2(P)\ge a$ for
every symmetric chain $P$ and that $\mu(\Ps)<a+10^{-12}$. It also checks \eqref{eq:Qh} for $r\le7$ and $2\le n\le40$. The
program \file{second\_check.py} shares no code with it and uses nothing from the proof. On seven trees with up to $30$ edges
it minimizes $\mu$ numerically by the ellipsoid method, with an unknown for every edge, and finds a lower and an upper bound
for the minimum that differ by at most $10^{-6}$. The largest eigenvalue of $B$ lies between them. The minimum on $T_{2,n}$
for $n=1,\dots,6$ is $0.500000$, $0.890388$, $0.962695$, $0.984800$, $0.993241$ and $0.996843$, rounded.

\section{Open questions}\label{sec:open}

Is it true that the conditions \eqref{eq:J} make it optimal never to stay at an inner vertex, as stated in \cite{J20}? The
argument of Section~\ref{sec:lower} works whenever the numbers $w_k$ that are defined as in Lemma~\ref{lem:w} are not
negative. More generally, which trees have a fastest mixing chain that never stays at an inner vertex? The trees in \cite{Ben}, with different numbers
of children on different levels, are the natural next case.

\subsection*{Acknowledgments}
The proofs, the programs and the text were made with generative AI tools under the author's direction. The author
takes full responsibility for the contents.

\end{document}